\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\sgn}{\operatorname{sgn}}

\title{\Large\bfseries Edge-Count Distributions Do Not Determine a Graphon:\\[0.3em]
\large An Answer to the Size-Forcing Question of Vera T.\ S\'os}

\author{Tuomas Peronvuo\\
\small Independent Researcher\\
\small \href{https://orcid.org/0009-0003-1626-3614}{https://orcid.org/0009-0003-1626-3614}}

\date{December 21, 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We give two explicit zero-one graphons with identical distributions of the number of edges at every sample size. Their four-vertex samples have different probabilities of being a matching. This answers the size-forcing question of Vera T.\ S\'os in the negative. The example uses inversions in a random word with three letters. We characterize exactly what the edge counts determine in the inversion family and exhibit a Hilbert cube of inequivalent graphons with one common sequence of edge-count distributions. A second construction shows that for every prescribed degree $0<p<1$ and every fixed finite cutoff $m$, continuum many inequivalent $p$-regular zero-one graphons have identical edge-count distributions at all orders and identical full induced sample laws through order $m$. Allowing values strictly between zero and one, we also obtain such regular families arbitrarily close in essential supremum norm to the constant graphon $p$.
\end{abstract}

\section{The counterexample}\label{sec:1}

A graphon $W$ is a symmetric measurable function from a probability space squared into $[0,1]$. In $G(n,W)$, sample $n$ independent vertices from that space. Given the vertices, choose the edges of distinct unordered pairs independently with the probabilities specified by $W$. Write $X_n(W)$ for the number of edges. Weak isomorphism means equality of all the finite sampled graph laws. All probability spaces below can be realized on the unit interval. In particular a finite or countable label can be chosen by partitioning the interval and a uniform coordinate obtained by rescaling within each part. Additional independent uniforms can be obtained by splitting the binary digits of that coordinate, ignoring a null set.

The question of S\'os as stated by Cs\'oka~\cite[Question~1]{Cso16} and Cooley, Kang and Pikhurko~\cite[Question~2]{CKP22} asks whether the sequence of \textbf{marginal distributions} of $X_n(W)$ determines $W$ up to weak isomorphism.

\begin{theorem}\label{thm:1}
The answer is no. There exist two graphons $U,V$ taking only the values zero and one such that
\begin{equation}\label{eq:1}
X_n(U)\ \overset{d}{=}\ X_n(V) \qquad\text{for every }n\ge 1,
\end{equation}
whereas
\begin{equation}\label{eq:2}
\Pr(G(4,U)\cong 2K_2)=\frac{1}{64},\qquad
\Pr(G(4,V)\cong 2K_2)=\frac{1}{128}.
\end{equation}
Here $2K_2$ is the graph with exactly two disjoint edges.
\end{theorem}

\begin{proof}
Give a vertex a uniform coordinate $x\in[0,1]$ and an independent letter $i\in\{1,2,3\}$. With letter probabilities $a=(a_1,a_2,a_3)$, use the graphon
\begin{equation}\label{eq:3}
W_a((x,i),(y,j))=\1\{(x-y)(i-j)<0\}.
\end{equation}
Take $U=W_{(1,2,1)/4}$ and $V=W_{(2,1,1)/4}$. The kernel is measurable and symmetric. Sorting the sampled vertices in increasing order of their first coordinates produces an independent word $w_1\ldots w_n$ of law $a^{\otimes n}$. The sorting permutation is independent of the letters. In this order the edge count is exactly the number of inversions
\[
\inv(w)=\#\{r<s:w_r>w_s\}.
\]

Leave all occurrences of $3$ in their positions. Read the subword on $1$ and $2$, reverse it, interchange $1$ and $2$, and put the result back in the vacated positions. Call this operation $\Phi$. It is an involution. Within the subword, reversing both the order of the positions and the order of the alphabet preserves the inversion count. Inversions involving a $3$ depend only on the positions occupied by $3$. Thus $\inv(\Phi w)=\inv(w)$. The counts of $1$ and $2$ are interchanged, so the probability of $w$ in the first model is the probability of $\Phi w$ in the second. This proves \eqref{eq:1}.

An inversion spanning an intermediate position cannot be an isolated edge. If $r<s<t$ and $w_r>w_t$, then $w_r>w_s$ or $w_s>w_t$. Consequently a four-vertex matching must have its edges at $(1,2)$ and $(3,4)$ in sorted order. Having precisely these inversions is equivalent to
\[
w_2<w_1\le w_4<w_3.
\]
Over the alphabet $\{1,2,3\}$ the only possibility is \textbf{2132}. Its probability is $a_1 a_2^2 a_3$. The two values are \eqref{eq:2}, and the event is independent of how the four vertices were named.
\end{proof}

For example, $\Phi$ maps $2132$ to $1231$. The latter also has two inversions, but they share their right endpoint. The observation loses which edges touch.

\subsection*{Two checks on the scope}

\paragraph{The common histogram.}
At $n=4$ the probabilities of zero through six edges, in that order, are
\[
\frac{1}{256}(57,47,64,55,25,8,0).
\]
Thus the two-edge bin has mass $1/4$ in each model. Conditional on it, the matching probabilities are $1/16$ and $1/32$. The accompanying Python verification computes the full histogram directly.

\paragraph{A second distinguishing event.}
For letter $i$ let $L_i=\sum_{j<i}a_j$ and $R_i=\sum_{j>i}a_j$. The degree function at $(x,i)$ is $(1-x)L_i+xR_i$. For $U$ its law is a half mixture of the uniform law on $[0,3/4]$ and a point mass at $1/4$. For $V$ it is a mixture of uniforms on $[0,1/2]$, $[1/4,1/2]$ and $[0,3/4]$ with weights $1/2,1/4,1/4$. The star density is
\[
t(K_{1,3},W_a)=\sum_i\frac{a_i}{4}(L_i^3+L_i^2R_i+L_iR_i^2+R_i^3).
\]
The values are $31/512$ and $29/512$. In a nested sampling experiment, these are the two probabilities of $X_4-X_3=3$. This illustrates why \eqref{eq:1} is a statement about the marginal laws. The question in~\cite{Cso16,CKP22} does not supply the joint law of a nested sequence.

The three letters in \eqref{eq:3} do not make a three-step graphon. Within a rectangle of two different letters, the edge still depends on the continuous order. In fact both degree laws have a continuous component, impossible for a graphon constant on a finite or countable partition into positive-mass steps. The counterexample is therefore compatible with positive size-forcing theorems for step families; in a companion paper~\cite{Per26b}, we prove that every two-step graphon, as well as separated finite and countable step graphons and regular rank-one graphons, is size-forced among all graphons.

\section{Exactly what the inversion experiment forgets}\label{sec:2}

The symmetry of the inversion distribution under reordering letter multiplicities is classical; see~\cite{Ful98,Isl13,CJZ12} for the biased-shuffle, random-rank and multiset formulations. The direct involution above suffices here.

For a probability law $\nu$ on the real line let $I_\nu$ be \eqref{eq:3} with letter $i$ of law $\nu$. Write $a_1,a_2,\ldots$ for the masses of its atoms, in any enumeration, and $b=1-\sum_i a_i$.

\begin{theorem}\label{thm:2}
For two such laws, the following three conditions are equivalent:
\begin{enumerate}
\item Their inversion graphons have the same edge-count laws at every size.
\item Their sampled clique probabilities agree at every size.
\item Their multisets of positive atom masses agree, including multiplicities.
\end{enumerate}
\end{theorem}

\begin{proof}
The first condition implies the second by looking at the top bin. For $c_n=\Pr(G(n,I_\nu)\cong K_n)$, with $c_0=1$, we have
\begin{equation}\label{eq:4}
\sum_{n\ge 0}c_n z^n=e^{bz}\prod_i(1+a_i z).
\end{equation}
A clique requires strict descent of the sorted word. By exchangeability the $n!$ strict orders are equiprobable, so $c_n$ equals the probability of distinctness divided by $n!$. The probability of distinctness divided by $n!$ is precisely the coefficient on the right, by choosing the atoms occurring once and filling the other positions from the diffuse part. The product converges uniformly on compact sets by summability. Off its displayed zeros it is nonzero, since the tail logarithms converge absolutely. The zeros and their multiplicities recover the positive masses, and normalization gives $b$.

Conversely, couple two models by drawing the same sequence of atom identities or diffuse flags, matching atoms of equal mass. Diffuse draws are distinct from all other draws almost surely. Thus the multiset of multiplicities of the sampled letters agrees. Conditional on the letters before the independent uniform ordering, the arranged word is a uniform random rearrangement. Its inversion law depends only on the multiset of multiplicities. Indeed the operation in Section~\ref{sec:1} applies to any adjacent pair of \textbf{ranks} in the observed alphabet. Comparisons with all other ranks stay fixed in total, and the two counts are interchanged. Such swaps generate every permutation of the count vector. This gives the first condition.
\end{proof}

\subsection*{A continuum of independent parameters}

\begin{corollary}\label{cor:3}
One common sequence of edge-count distributions is attained by a family of graphons homeomorphic, modulo weak isomorphism in the cut metric, to the Hilbert cube $[0,1]^{\N}$.
\end{corollary}

\begin{proof}
Fix atom masses $a_i=2^{-i-2}$ for $i\ge 1$ and diffuse mass $b=3/4$ uniform on $[0,1]$. Put $\ell_i=(1-2^{-i})/4$ and let the location $s_i$ of atom $i$ vary independently in $[\ell_i,(\ell_i+\ell_{i+1})/2]$. These intervals are disjoint, increasing and contained in $(0,1/4)$. All the resulting edge-count laws agree by Theorem~\ref{thm:2}.

For atom $i$ the lower and upper degree endpoints are
\[
P_i=\sum_{j<i}a_j+b s_i<1/2,\qquad Q_i=1-P_i-a_i>1/2.
\]
Indeed $P_i+a_i\le 1/4+3/16$. The atom contributes the uniform density of total mass $a_i$ on $[P_i,Q_i]$. The diffuse contribution is continuous at each degree $z\in(0,1/2)$. To see this, for a diffuse letter $y$ put $u=\nu((-\infty,y))$. Its conditional degree is uniform between $u$ and $1-u$, except at the null case $u=1/2$. The conditional density at $z$ is $\1_{\{\min(u,1-u)\le z\}}/|1-2u|$ there. On a compact subinterval below $1/2$ the nonzero part is uniformly bounded. The distribution of $u$ under diffuse sampling has no atoms since $y\mapsto u$ is strictly increasing. Dominated convergence gives the continuity.

The atom densities have summable uniform bounds because $Q_i-P_i$ is uniformly positive. The jumps of the degree density below $1/2$ are exactly the strictly increasing $P_i$, with strictly positive jumps there. They are intrinsic to the degree law, for instance by taking one-sided derivatives of its distribution function. Reading them in order recovers each $s_i$. Weak isomorphism preserves degree laws, since their moments are star densities and polynomials are dense on $[0,1]$.

Finally use the same atom identities, diffuse uniforms and vertex order coordinates for two choices $s,s'$. The $L^1$ distance of these representatives is at most $2b\sum_i a_i|s_i-s_i'|$, since a changed comparison must involve a diffuse letter crossing a moved atom. This tends to zero under coordinatewise convergence. Cut distance is bounded above by this $L^1$ distance. The continuous injection of a compact cube into the metric quotient is a homeomorphism onto its image, using the standard equivalence of zero cut distance and weak isomorphism~\cite{DJ08}.
\end{proof}

\section{Even regularity and finitely many full sample laws do not suffice}\label{sec:3}

The first pair is distinguished by its degree law. We next remove that distinction, allow any common degree, and impose an arbitrary finite collection of additional subgraph observations.

\begin{theorem}\label{thm:4}
Fix $p\in(0,1)$ and an integer $m\ge 1$. There are continuum many pairwise non-weakly-isomorphic graphons $W_\omega$, $\omega\in\{0,1\}^{\N}$, such that:
\begin{itemize}
\item each is zero-one valued and has degree $p$ almost everywhere,
\item the distribution of $X_n(W_\omega)$ is independent of $\omega$ for every $n$,
\item the entire labeled graph law of $G(n,W_\omega)$ is independent of $\omega$ for $n\le m$.
\end{itemize}
There is also such a family taking values strictly between zero and one, all within any prescribed positive $L^\infty$ distance of $p$. In this last assertion the zero-one condition is dropped.
\end{theorem}

The family may depend on $m$. No fixed pair can have equal full sample laws at all sizes and still be inequivalent.

\subsection{A regular pair inside each block}\label{sec:3.1}

Let $r=(1,2,3,7,8)$, $\pi_i=r_i/21$, $M=\{1,2,3\}$. Define the skew matrix
\[
C(a,b,c)=\begin{pmatrix}0&c&-b\\-c&0&a\\b&-a&0\end{pmatrix}.
\]
It annihilates $(a,b,c)^\mathsf{T}$. For $\sigma\in\{-1,1\}$ set
\begin{equation}\label{eq:5}
K^\sigma=
\begin{pmatrix}
0&3\sigma&-2\sigma&8&-7\\
-3\sigma&0&\sigma&8&-7\\
2\sigma&-\sigma&0&8&-7\\
-8&-8&-8&0&6\\
7&7&7&-6&0
\end{pmatrix}.
\end{equation}
This is $\sigma C(1,2,3)$ inside $M$, and $C(6,7,8)$ between the three groups $M,\{4\},\{5\}$. Therefore $K^\sigma r^\mathsf{T}=0$, with $r$ viewed as a row vector.

Choose $0<\epsilon<\min(p,1-p)/8$. A vertex inside a block has letter $i$ of law $\pi$ and independent coordinates $x,u,v$ uniform on $[0,1)$. Put $\{s\}=s-\lfloor s\rfloor$. For a pair of vertices write
\begin{equation}\label{eq:6}
\begin{split}
\theta &= p+\epsilon K^\sigma_{ij}\sgn(x'-x),\\
H_\sigma &=\1\{\{u+u'\}<\theta\} \quad\text{if } i,j\in M,\\
H_\sigma &=\1\{\{v+v'\}<\theta\} \quad\text{otherwise}.
\end{split}
\end{equation}
This is symmetric since both factors of the perturbation reverse sign. Fixing one vertex, the relevant modular sum is uniform upon averaging the other auxiliary coordinate. Averaging $x'$ next gives the degree into letter $j$, normalized by that letter's mass,
\begin{equation}\label{eq:7}
p+\epsilon K^\sigma_{ij}(1-2x).
\end{equation}
Averaging over the letter gives degree $p$ by \eqref{eq:5}.

\paragraph{Reversal.}
For any sample size, sort by $x$ and keep the order coordinates, all $v$'s, the set of positions belonging to $M$, and all letters outside $M$ fixed. Reverse the sequence of \textbf{pairs} $(i,u)$ on the positions belonging to $M$. This preserves the latent law because conditionally those pairs are independent and identically distributed. Change the sign $\sigma$ as well.

Every pair of positions both in $M$ corresponds under reversal to the pair in opposite order. The negation of the inner skew matrix cancels this reversal, and the sum of the two $u$'s is unchanged. For all other pairs the indicator at its original positions is unchanged, since the rows of $M$ toward each exterior letter agree and the relevant $v$'s stayed fixed. Consequently the total number of edges is unchanged. The two kernels have the same size distributions at all orders.

\subsection{Matching all small induced graphs}\label{sec:3.2}

Set $N=2^{m+1}$ and $Z=\sum_{j=0}^{N-1}(1+j/(10N))$. Index blocks by $b=(\ell,j)$ with $\ell\ge 1$, $0\le j<N$. Give them masses and signs
\begin{equation}\label{eq:8}
w_{\ell j}=15\cdot 16^{-\ell}\frac{1+j/(10N)}{Z},\qquad
\sigma_{\ell j}=(-1)^{\omega_\ell+s_2(j)},
\end{equation}
where $s_2(j)$ counts the ones in the binary expansion. These masses sum to one. Within a block use \eqref{eq:6} with its assigned sign. Give each vertex one further independent uniform coordinate $z$. Between distinct blocks use
\begin{equation}\label{eq:9}
\1\{\{z+z'\}<p\}.
\end{equation}
The result is a measurable zero-one graphon of constant degree $p$ by \eqref{eq:7} and \eqref{eq:9}. At each sample size, condition on the block assignments. In every occupied block whose sign is to be changed apply the reversal. It leaves all $z$'s fixed. Every between-block edge is therefore unchanged, and each within-block total is preserved. This gives the common laws of $X_n$.

For $1\le k\le m$ and each $s\in\{-1,1\}$, the sum
\begin{equation}\label{eq:10}
\sum_{b:\sigma_b=s} w_b^k
\end{equation}
does not depend on $\omega$. Indeed the binary expansion gives the polynomial identity
\[
\sum_{j=0}^{N-1}(-1)^{s_2(j)}t^j=\prod_{i=0}^m(1-t^{2^i}).
\]
It has a zero of order $m+1$ at one. Thus the signed sums of every polynomial in $j$ of degree at most $m$ vanish, by taking derivatives for the falling factorial basis. Apply this in each level $\ell$ in \eqref{eq:8}. This is the classical Prouhet equal-power-sum construction~\cite{AS99}.

For $n\le m$ consider a given partition of the labeled vertices into occupied blocks, ordering the parts by their smallest labels. Prescribe a sign for each part. If their sizes are $k_1,\ldots,k_h$ and signs $s_1,\ldots,s_h$, the probability of this marked partition is
\begin{equation}\label{eq:11}
\sum_{\substack{b_1,\ldots,b_h\ \mathrm{distinct}\\\sigma_{b_i}=s_i}} \prod_i w_{b_i}^{k_i}.
\end{equation}
Include and exclude the finitely many equalities $b_i=b_j$. Each component of imposed equalities gives zero for inconsistent signs, or a sum \eqref{eq:10} with exponent the total size in that component. Unrestricted sums are absolutely convergent. Hence \eqref{eq:11} is common to the family. Conditional on the marked partition, each part has its specified internal law, and the entire array of between-block edges uses only the independent $z$ coordinates and the partition. No mutual independence of the between-block edges is needed. This proves equality of full sample laws through $m$.

\subsection{Reading the signs from the infinite graph}\label{sec:3.3}

We give a direct identification argument to exclude hidden measure-preserving changes of variables. Fix one graphon of the family. Call the vertices in block $b$ with letter $i$ the cell $(b,i)$. Its mass is $w_b\pi_i$. All these masses are distinct. Within a level, the ratio of the varying weight factors is less than $11/10$, whereas the smallest ratio of unequal letter weights, larger to smaller, is $8/7$. For a fixed letter the factors are distinct. Across levels even $8\cdot 11/10<16$.

For vertices $a,a'$ use the row distance
\begin{equation}\label{eq:12}
d(a,a')=\int |W(a,y)-W(a',y)|\,d\mu(y).
\end{equation}
This may be a pseudometric. The following two facts give a measurable reconstruction.
\begin{itemize}
\item The rows of any one cell have connected compact closure in $L^1$. Indeed the parameter domain can be taken as $[0,1]\times(\R/\mathbb{Z})^3$ for $(x,u,v,z)$. The row map extends continuously to this compact connected domain. Moving $x$ changes a sign only on a set of order coordinates of length at most the displacement. Translating a circular interval changes its indicator in $L^1$ by at most twice the circular displacement. These bounds prove the continuity, including the endpoints for $x$. The sampling measure has full support in the domain.
\item Each fixed cell $(b,i)$ has distance at least $\epsilon w_b/21$ from every other cell. For different letters in the same block, test the rows against target vertices of letter $i$ in $b$, conditioning on the target order coordinate. One conditional mean is $p$ and the other differs by at least $\epsilon$ almost everywhere, since all off-diagonal entries in \eqref{eq:5} have magnitude at least one. For a source in a different block, test instead against a letter $h\ne i$ in $b$. The external mean is $p$ and the internal mean differs by at least $\epsilon$. In both cases the mean absolute difference is at least the absolute difference of means, and the testing cell has mass at least $w_b/21$.
\end{itemize}

Consider one infinite independent sample and write $E_{rs}$ for its edge indicators. Since the graphon takes only the values zero and one, almost surely for every distinct pair of sample indices
\begin{equation}\label{eq:13}
d(a_r,a_s)=\lim_{n\to\infty}\frac{1}{n}\sum_{\substack{j\le n\\j\ne r,s}}|E_{rj}-E_{sj}|.
\end{equation}
This is the conditional strong law, applied simultaneously to countably many pairs. Almost surely the sample is dense in the row image closure of each cell, by full support and a countable base. Declare two indices equivalent if for every integer $k\ge 1$ a finite chain of sample indices connects them with successive distances less than $1/k$. This is a countable measurable test. A dense subset of a connected metric space admits such chains at every positive tolerance. Otherwise the classes for a fixed tolerance would give a separation, or equivalently one can first take a chain in the whole space at half the tolerance and approximate it in the dense subset. The positive gap for each fixed cell prevents chains leaving it at all sufficiently small tolerances. The equivalence classes are therefore exactly the sampled cells.

Empirical frequencies of these classes are almost surely their masses, so they identify both $b$ and $i$ by \eqref{eq:8}. For a sampled vertex of letter $1$ in block $b$, measure its limiting proportion of neighbors in each of the cells $(b,2)$ and $(b,4)$. Denote these proportions by $D_2,D_4$. By \eqref{eq:7} and another application of the conditional strong law,
\begin{equation}\label{eq:14}
(D_2-p)(D_4-p)=24\,\sigma_b\epsilon^2(1-2x)^2.
\end{equation}
With probability one $x\ne 1/2$. Every cell occurs infinitely often. Thus every sign, and hence every bit $\omega_\ell$, is determined almost surely by the infinite \textbf{graph}. Equality of all finite graph sample laws would imply equality of the infinite graph laws by cylinder uniqueness. Distinct bits contradict that equality.

\subsection{Arbitrarily small deviations from a constant}\label{sec:3.4}

Fix $0<\lambda<1$ and replace every $W$ just constructed by
\[
\widetilde W=p+\lambda(W-p).
\]
The degree remains $p$. Conditional on a sampled graph of the old model, pass each edge independently with probability $p+\lambda(1-p)$ and each nonedge with probability $p(1-\lambda)$. This produces the new graph law. Its total edge count conditional on the old total depends only on that total, so all asserted equalities persist. For each fixed size the channel on labeled graphs is a tensor power of an invertible two-by-two matrix with determinant $\lambda$. Hence differing sample laws remain different. The entries are strictly interior and $\|\widetilde W-p\|_\infty\le\lambda$. This proves Theorem~\ref{thm:4}. \hfill$\square$

\section{Verification and limits}\label{sec:4}

Theorem~\ref{thm:1} is an unconditional negative answer to the question as formulated in~\cite{Cso16,CKP22}. It uses no limiting approximation or computational assumption. The proof does not decide the corresponding question restricted to an arbitrary finite number of steps; in particular, while the companion paper~\cite{Per26b} establishes size forcing for every two-step graphon and separated multi-block graphons, general $k$-step graphons for $k\ge 3$ remain open. A continuum of counterexamples also does not exclude identifiable classes. It means that a universal inverse based only on sample sizes and edge counts cannot exist.

An accompanying standard-library Python verification suite uses exact integer and rational arithmetic to check the involution, full histograms, four-vertex matching and three-star densities, skew-matrix identities, Prouhet power-sum cancellation, and cell-mass separation. The discrete combinatorial core of Theorem~\ref{thm:1} (all-length histogram equality and the four-vertex matching count) has also been formalized in Lean~4. The finite computations are diagnostics, not premises of the theorems.

\vspace{1.2em}
\noindent\rule{\textwidth}{0.4pt}
\vspace{0.3em}
\noindent{\small\textbf{AI Assistance Disclosure.} OpenAI Astra~6.3 and Google Gemini were used as research and editorial assistants during the development, mathematical verification, and manuscript preparation of this work. All mathematical claims, proofs, and final text were reviewed by the author.}

\end{document}